\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathpazo,microtype,booktabs,xcolor,fancyhdr}
\usepackage[letterpaper,textwidth=6.23in,textheight=9.00in,top=1in,headheight=15pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{titlesec}
\definecolor{ink}{HTML}{142F45}
\definecolor{sea}{HTML}{06625F}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdftitle={Simultaneous multiplicities of prime multiplicative orders under Schinzel's Hypothesis H},
 pdfsubject={Conditional theorem for compatible finite sets of positive bases},
 pdfauthor={Edgar A Espinoza}]{hyperref}
\pdftrailerid{}
\fancypagestyle{opening}{\fancyhead{}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.6em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{6pt}
\titleformat{\subsection}{\normalsize\bfseries\color{sea}}{\thesubsection}{.6em}{}
\titlespacing*{\subsection}{0pt}{9pt}{4pt}
\newtheorem*{main}{Theorem A}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\newtheorem*{lemz}{Lemma Z}
\theoremstyle{definition}
\newtheorem*{hyp}{Schinzel's Hypothesis H}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\rad}{rad}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{\color{sea}#1.}\enspace}
\begin{document}
\thispagestyle{opening}
\noindent{\color{sea}\footnotesize\textsc{Number theory}\hfill\textsc{Conditional result}}
\par\vspace{5pt}\hrule height .5pt
\vspace{15pt}
{\centering\LARGE\bfseries\color{ink}
Simultaneous multiplicities of prime\\[3pt]
multiplicative orders under Schinzel's\\[3pt]
Hypothesis H\par}
\vspace{10pt}
{\centering\normalsize\color{ink}
Edgar Espinoza\par
\smallskip
\textit{Independent Researcher | Mission J3}\par}
\vspace{13pt}
\begingroup\small\leftskip=1.6em\rightskip=1.6em
\noindent\textbf{Abstract.}
Assume Schinzel's Hypothesis H. Let $B$ be a nonempty finite set of integers
at least two, all of the same parity and either all divisible by three or all
prime to three. Given positive integers $k_b$, there are infinitely many
primes $p$ for which each $b\in B$ has order exactly $p$ modulo at least
$k_b$ distinct primes. The local construction is unconditional. It uses
positive exponents in the zero residue class to impose quadratic characters
simultaneously. A linear application of H then selects prime multipliers.
These determine a second family of polynomials to which H applies.
For $B=\{2\}$ the conclusion concerns the number of distinct prime factors
of Mersenne numbers of prime exponent.\par
\endgroup
\section{Introduction}
Fix an integer $b\ge2$. At a prime $q\nmid b$, let $\ord_q(b)$ be the least
positive $d$ with $b^d\equiv1\pmod q$. We study the size of a fibre of this map,
\[
 E_b(d)=\#\{q\text{ prime}:q\nmid b,\ \ord_q(b)=d\}\qquad(d\ge1).
\]
Each fibre is finite, since all its members divide $b^d-1$. How large can
several such fibres be at the \emph{same prime} $d=p$? The distinction
between the two primes matters. Our index $p$, also called the conductor here, is common to all bases.
The witness primes $q$ may vary with the base.

\begin{main}[conditional simultaneous multiplicity]
Assume Hypothesis H. For every nonempty finite $B\subset\Z_{\ge2}$ of
one parity with either $3\mid b$ for all $b\in B$ or $3\nmid b$ for all
$b\in B$, and for every $(k_b)_{b\in B}\in\Z_{\ge1}^{B}$, there are
infinitely many distinct primes $p$ satisfying
\begin{equation}\label{goal}
                   E_b(p)\ge k_b\qquad(b\in B).
\end{equation}
\end{main}

Call such a set \emph{compatible}. The order of choice in the theorem
allows the primes to depend on the entire vector. For fixed $B$ one could
ask for a single common lower bound and take the maximum of the $k_b$.
Keeping the vector visible lets us assign one polynomial to each requested
witness, including when two bases are powers of the same integer.

\newpage
\subhead{Earlier order problems}
Schinzel and W\'ojcik \cite{SW} proved that two rationals other than
$0,\pm1$ have equal orders at infinitely many prime moduli.
Pappalardi and Susa \cite{PS} studied densities for tuples, and
J\"arviniemi \cite[Cor.~1.2 of the preprint]{Jar} obtained positive density for
tuples of positive rationals, each different from 1 under the generalized Riemann hypothesis.
For comparisons of orders and extensions to other fields see
Just and Pollack \cite{JP} and Pollack \cite{PV,PN}. Simultaneous primitive
roots \cite{AP} and the conditional equal-order constructions of
Fouad \cite[Chs.~4--5]{Fouad} and Anwar \cite{Anwar} concern one varying
modulus. Its common order need not be prime.

\subhead{The prime-index precedent}
Write $\Phi_p(b)=1+b+\cdots+b^{p-1}$. W\'ojcik's work on Lehmer
numbers \cite{W3,W} comes closer. For any fixed finite list of positive bases
$b\ge2$, take $(\alpha,\beta)=(b,1)$ in \cite[Thm.~2]{W}.
Here $(\alpha+\beta)^2=(b+1)^2$, $\alpha\beta=b$ and the ratios generate
a torsion-free group in $\Q_{>0}$. At odd prime indices the Lehmer values
are precisely $\Phi_p(b)$. The proof, using the ideal-class construction
of \cite[Lemma~5]{WA}, gives under H a fixed positive integer $h$ and
infinitely many primes $p$ with a \emph{common} prime divisor $q=hp+1$
of all these values \cite[pp.~45--46, (5)--(6)]{W}.

For each fixed $b$, Stewart's large-factor theorem
\cite[Thm.~1, (7) in the preprint]{Stewart} gives
$P^+(\Phi_p(b))/p\to\infty$ as $p\to\infty$, where $P^+$ denotes
the largest prime factor. Indeed $(b+1)^2$ and $b$ are nonzero integers
and $b/1$ is not a root of unity. Thus for all large $p$ in the same
sequence each base has a second prime factor exceeding $hp+1$.
Both exceed $p$ and have order $p$ by Lemma~\ref{floor} below. Finiteness of the list
allows one threshold. This two-witness deduction combines the two
papers. Mere compositeness would allow a prime power.

The question in \eqref{goal} is how to prescribe arbitrarily many
distinct witnesses. Our construction makes $q_i-1=2\ell_i p$ and
forces the order to divide both $\ell_i p$ and $2m_i p$, with
$\gcd(\ell_i,2m_i)=1$. Choosing the $\ell_i$ will be the first use of H.

\section{Definitions and preliminary results}
Let $\omega(N)$ count distinct prime divisors of a positive integer $N$.
Write $\mathbf1_C$ for the indicator of a condition $C$.

\begin{lemma}\label{floor}
For every $b\ge2$ and prime $p$,
$E_b(p)=\omega(\Phi_p(b))-\mathbf1_{p\mid b-1}$.
For every odd prime $p$ this count is at least one.
\end{lemma}
\begin{proof}
A prime dividing the sum is prime to $b$ and its order divides $p$.
Order one forces $b\equiv1$ there, so the sum reduces to $p$ and the
prime must be $p$. Conversely $p\mid b-1$ gives this exception. Every
prime of order $p$ divides the sum by cancellation of $b-1$.
For odd $p\mid b-1$, expand the sum at $b=1$. Its constant is $p$,
its linear coefficient is $\binom p2$, and remaining terms are multiples
of $(b-1)^2$. Hence $\Phi_p(b)\equiv p\pmod{p^2}$. Since $\Phi_p(b)>p$,
a different factor exists. In the absence of an exception any prime
factor works.
\end{proof}

\newpage
\subhead{The prime-value hypothesis}
A finite nonempty family $\mathcal F$ of pairwise nonassociate
polynomials in $\Z[t]$ is \emph{admissible} here if each is nonconstant,
irreducible in $\Z[t]$ and has positive leading coefficient, and
\begin{equation}\label{adm}
  \text{for every prime }r\text{ there exists }a\in\Z
  \text{ with }\quad\prod_{f\in\mathcal F} f(a)\not\equiv0\pmod r .
\end{equation}
The same residue $a$ must work for all the forms at that prime. In
particular \eqref{adm} rules out any prime dividing all coefficients of
even one form.

\begin{hyp}[{\cite{SS,Err}, cf.~\cite[p.~43]{W}}]
For every fixed admissible family $\mathcal F$, infinitely many positive
integers $t$ make $f(t)$ prime for every $f\in\mathcal F$.
\end{hyp}
Write $H(\mathcal F)$ for this conclusion for one family.
The conjecture includes its restriction to linear polynomials.
All uses below are pointwise. We use the Chinese remainder theorem (CRT),
Fermat's little theorem, Euler's criterion, quadratic reciprocity with
its supplementary laws, and Gauss's lemma in their usual forms.

\section{Simultaneous local construction}
Fix a compatible $B$ and put $s=|B|$. Let $R$ be the set of odd primes
dividing $\prod_{b\in B}b$, and $\rho=\prod_{r\in R}r$, with empty products
equal to one. Define
\[
 S_0=\{r\text{ prime}:5\le r\le s+2,\ r\notin R\},\quad
 Q_0=\lcm\big(\{2\}\cup\{r-1:r\in R\cup S_0\}\big).
\]
We seek residues for an integer $n$ so that $n-b^{\mu_b}$ can later be prime.
At every $r\in R$ we also prescribe the future index $p$ modulo $r$.
This second residue, denoted $\pi_r$, controls $1+2(n-b^{\mu_b})p$.
At 2 put $\pi_2=3\bmod4$.

\subhead{Two different sets of prime factors}
Write $v_r(b)$ for the exponent of $r$ in $b$. The squarefree part
$b_0$ and the radical are
\[
 b_0=\prod_{v_r(b)\ {\rm odd}}r=2^{\epsilon_b}b_1,\qquad
 \epsilon_b=v_2(b)\bmod2,\qquad \rad(b)=\prod_{r\mid b}r .
\]
Here and below products over divisors denoted $r$ are over primes.
Thus $b/b_0$ is a square and $b_1$ is odd. For $b=45$ we have
$b_0=5$ and $\rad(b)=15$. Modulo 3 one must still avoid zero in
every polynomial, although 3 contributes no sign to the character of 45.

For odd positive $d$ write $\chi(d)=(-1)^{(d-1)/2}$.
For odd prime $r$ use the Legendre symbol $(a/r)$, and for any odd $y$
write $(2/y)=(-1)^{(y^2-1)/8}$. In particular $\chi$ is multiplicative.
We now specify all local data using $B$ alone.

\newpage
\begin{lemz}[zero exponent class]
Take $\mu_b=\mu=Q_0$ if $Q_0\ge3$ and $\mu=4$ otherwise.
There are simultaneous residues $n\equiv\nu_r$ at the places below
and parameters $\pi_r$ for $r\in R$ with the following properties.
The differences $c_{b,r}=\nu_r-b^\mu$ are units at every indicated
place, for all $b$. At $r\in S_0$, $\nu_r$ avoids $0,1$ and every
$b^\mu$. At every $r\in R$, $\nu_r,\pi_r$ and
$1+2c_{b,r}\pi_r$ are nonzero for every $b$. Moreover, writing
$s_2=(2/(1+2\nu_8\pi_2))$, one has
\begin{equation}\label{sign}
 s_2^{\epsilon_b}\chi(b_1)
       \prod_{r\mid b_1}\leg{1+2c_{b,r}\pi_r}{r}=1
       \qquad(b\in B).
\end{equation}
\end{lemz}
\noindent
The first column of Table~\ref{loc} gives the modulus. Entries in the
last two columns give $1+2c_{b,r}\pi_r$ in the two cases when required.
All fractions at an odd prime are field operations.
\begin{table}[ht]
\centering
\small\renewcommand{\arraystretch}{1.24}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Place & $\nu_r$ & parameter & $r\mid b$ & $r\nmid b$\\
\midrule
$8$, even bases & $1$ & $\pi_2=3$ & --- & ---\\
$8$, odd bases & $2$ & $\pi_2=3$ & --- & ---\\
$3\notin R$ & $2$ & --- & --- & ---\\
$3\in R$ & $1$ & $2$ & $2$ & impossible\\
$r\in S_0$ & $2$ & --- & --- & ---\\
$5\in R$ & $3$ & $3$ & $4$ & $3$\\
$r\in R,\ r\ge7$ & $2$ & $(4\chi(r)-1)/4$ & $4\chi(r)$ & $(1+4\chi(r))/2$\\
\bottomrule
\end{tabular*}
\caption{Residues for the negative shifts $-b^\mu$ before choosing targets.}
\label{loc}
\end{table}

\begin{proof}
The exponent is positive, even, at least four and divisible by $Q_0$.
At the listed odd primes $b^\mu$ is zero on nonunits and one on units.
At 8 it is zero for even bases and one for odd bases. Thus the
differences are $1\bmod8$ and are units at all odd places by the table.
At 3 the two alternatives exhaust the possibilities by compatibility.
The auxiliary forbidden set at $r\in S_0$ reduces to $\{0,1\}$.
The moduli are pairwise coprime, so CRT supplies the joint class.

At 3 the factor is $5\equiv2$, of symbol $-1$. At 5 the two possible
values are $19\equiv4$ and $13\equiv3$, with the first a square.
At $r\ge7$ write $w=4\chi(r)$. Then $w\ne0,\pm1$ in $\F_r$ since
only primes dividing $4,3,5$ could interfere. This proves all required
nonvanishing, including that of $\pi_r$. For $r\mid b$ the symbol is
$(w/r)=\chi(r)$, also the answer at 3 and 5 by the calculations above.

The odd symbols multiply to $\chi(b_1)$. At 8 the formal argument
$1+2\nu_8\pi_2$ is $7$ for even bases and $5$ for odd bases, modulo 8.
In the latter case $\epsilon_b=0$, hence always $s_2^{\epsilon_b}=1$.
The remaining product in \eqref{sign} is $\chi(b_1)^2=1$.
\end{proof}

\newpage
\section{Arbitrary multiplicity vectors}
Fix the data just constructed. Now prescribe the positive integers $k_b$.
Label the $K=\sum_b k_b$ requests by $i=1,\dots,K$ and assign to them
bases $b_i$ so that $b$ occurs $k_b$ times. Put
\[
\begin{split}
 S&=\{r\text{ prime}:5\le r\le K+1,\ r\notin R\},\\
 Q&=\lcm\big(\{2\}\cup\{r-1:r\in R\cup S\}\big),
 \qquad D=\lcm(Q_0,Q).
\end{split}
\]

\begin{lemma}[lifting]\label{lift}
One can extend the active local data to $S$, preserving the conclusions
of Lemma Z at $8,3,R$ and the required exclusions at $S$, for every
choice $m_i\in\mu+D\Z_{\ge0}$ in place of $\mu$ at label $i$.
\end{lemma}
\begin{proof}
Keep every residue on $S_0\cap S$. If $K=s$, only the possible prime
$s+2$ drops out. If $K=s+1$, the sets agree. Any new prime
$r\in S\setminus S_0$ is greater than $s+2$. We may choose
\[
 \nu_r\notin\{0,1\}\cup\{b^\mu:b\in B\}\pmod r
\]
because the right side has at most $s+2$ residues. This count uses the
number of bases, even when the number of requests exceeds $r$.
At each active odd prime, a unit base has $b_i^{m_i}=b_i^\mu$ in
$\F_r$ since $r-1\mid D$, and a nonunit still gives zero. The
power modulo 8 is unchanged by parity and size. The auxiliary primes require no character parameters. Thus the
parameters on $R$ and the sign identity survive. At new primes the value of
$b^\mu$ need not be one.
\end{proof}

\begin{lemma}[distinct shifts]\label{shift}
The exponents can be chosen in these progressions so that the integers
$d_i=b_i^{m_i}$ are pairwise distinct. Every permitted prefix with
distinct powers can be completed.
\end{lemma}
\begin{proof}
For the next label, $b_i^m$ is strictly increasing and unbounded along
its progression. Each earlier power excludes at most one exponent.
Choose a power larger than the entire prefix and continue. In particular
there are no repeated exponents for one base. This argument needs no
multiplicative independence.
\end{proof}

\subhead{The fixed linear family}
Let $n_0$ be the least positive CRT representative of the active
residues and define
\begin{equation}\label{linear}
 M=24\,\prod_{\substack{r\in R\\r\ge5}} r\,
       \prod_{r\in S}r,\qquad n(u)=n_0+Mu,\qquad
 G_i(u)=n(u)-d_i .
\end{equation}
Only the $K$ polynomials $G_i$ will be required to be prime.
There is no primality condition on $n(u)$.

\newpage
\section{Prime multipliers and the nonlinear family}
\subsection{The first application of H}
\begin{prop}\label{linearprime}
The family $G_1,\ldots,G_K$ of \eqref{linear} is admissible.
Assuming its linear instance of H, choose a positive $u$ for which
\[
 n=n(u)>2\max_i d_i+1,\qquad \ell_i=G_i(u)\text{ is prime for every }i .
\]
The $\ell_i$ are distinct, are $1\bmod8$, exceed both $\max B$ and $m_i$,
and satisfy $\ell_i>n/2$. Also $(n,\rho)=1$ and each odd prime factor
of $n$ exceeds $K+1$.
\end{prop}
\begin{proof}
At a prime dividing $M$, no $G_i$ vanishes at any argument by the local
construction and lifting. Otherwise the prime exceeds $K+1$, and each
form removes one residue. This proves \eqref{adm}. It implies primitivity,
so the distinct linear polynomials with leading coefficient $M>0$ are
irreducible and pairwise nonassociate. H gives unboundedly many positive
arguments, allowing the size condition.

Put $U=\max_i d_i$. Now $\ell_i=n-d_i>n/2>U$, and
$U\ge\max B$ because every base occurs. Also $d_i\ge2^{m_i}>m_i$.
Distinctness and the residue at 8 follow from the shifts and the table.
No odd base prime divides $n$, and every other odd
prime up to $K+1$ is excluded from dividing $n$ by the residue at 3
or at $S$.
\end{proof}
For completeness, $\ell_i\nmid n(n-1)$ since $n\equiv d_i\pmod{\ell_i}$
and $1<d_i<\ell_i$. If $r$ is an odd prime dividing $n(n-1)$, then
$\ell_i\mid r-1$ would give $2\ell_i\mid r-1<n$, an impossibility.
Also no odd prime outside $R$ up to $K+1$ divides $n-1$, by the exclusions
at 3 and $S$. Only the safeguards for $n$ will be needed below.

\subsection{Fixing the coefficients}
Fix this one choice of $u,n,\ell_1,\dots,\ell_K$ for the rest of the proof.
All subsequent algebra applies to any such tuple. Set $L=\prod_i\ell_i$.
For each $i$, let $e_i$ be the least positive integer satisfying
\[
 e_i\equiv-1\pmod{\ell_i},\qquad e_i\equiv0\pmod{L/\ell_i},
 \qquad A=\prod_{j=1}^K\ell_j^{e_j}.
\]
A congruence modulo 1 is vacuous. The factors $\ell_i$ of $L$ are distinct,
so CRT applies, and
\begin{equation}\label{root}
 \ell_i A=w_i^{\ell_i},\qquad
 w_i=\ell_i^{(1+e_i)/\ell_i}\prod_{j\ne i}\ell_j^{e_j/\ell_i}\in\Z_{>0}.
\end{equation}
Indeed each exponent in $w_i$ is integral by the congruences for the
corresponding $e_j$. This identity will give one of the two order bounds.

\newpage
\subsection{A power congruence and the integral polynomials}
Write $n=2^v n_o$ with $n_o$ odd. Choose integer representatives of the
$\pi_r$ and use $\pi_2=3$. We require
\begin{equation}\label{crt}
 A x_0^L\equiv
 \begin{cases}
  1 &\pmod {n_o},\\
  1+2n\pi_2 &\pmod {2^{v+3}},\\
  1+2n\pi_r &\pmod r\quad(r\in R).
 \end{cases}
\end{equation}
\begin{lemma}\label{power}
There is exactly one solution class to \eqref{crt} modulo $8n\rho$.
Its elements are units modulo $8n\rho$.
\end{lemma}
\begin{proof}
The indicated moduli are pairwise coprime. All right sides are units.
Indeed for $r\in R$ choose a base divisible by $r$, so that $n$ reduces
to the corresponding difference $c_{b,r}$. Lemma Z gives the assertion
for that row. Also $A$ is a unit at all the moduli by
Proposition~\ref{linearprime} and $\ell_i\nmid n$.

On the units modulo $2^{v+3}$, raising to $L$ is bijective since $L$ is odd.
At $r\in R$ each $\ell_i>r$ and thus $\gcd(L,r-1)=1$.
For $r^a\parallel n_o$, no $\ell_i$ divides $r^{a-1}(r-1)$ by the
safeguards just proved. In each case the power map is inverted by an
exponent inverse to $L$ modulo the group order. Apply this after division
by $A$, then combine the unique classes by CRT.
\end{proof}

Take the least positive representative $x_0$ and set
\begin{equation}\label{forms}
 \begin{aligned}
 N&=128n\rho,\qquad X=x_0+Nt,\\
 F_0(t)&=\frac{AX^L-1}{2n},\qquad
 F_i(t)=2\ell_i F_0(t)+1\quad(1\le i\le K).
 \end{aligned}
\end{equation}
The step $N$ is a convenient multiple of the solution modulus.
In particular \eqref{crt} holds with $X$ for every integer $t$.
The first two rows make $2n\mid Ax_0^L-1$. All positive-degree
coefficients of $AX^L-1$ contain $N$, proving integrality coefficient
by coefficient. More explicitly, for $1\le j\le L$ the coefficient of
$t^j$ in $F_0$ is
\[
 64\rho A\binom Lj x_0^{L-j}N^{j-1}.
\]
This expression will also be useful at primes dividing $n$.
Substituting $\ell_i=n-d_i$ gives
\begin{equation}\label{ident}
 nF_i=\ell_i AX^L+d_i,\qquad
 F_0\equiv3\pmod4,\qquad F_0\equiv\pi_r\pmod r\quad(r\in R).
\end{equation}
Indeed $2^{v+3}\mid 2n(F_0-\pi_2)$ leaves $4\mid F_0-\pi_2$,
and $2n$ is a unit at $R$. The forms have degree $L$ with positive,
pairwise distinct leading coefficients in the ratios $1,2\ell_1,\dots,2\ell_K$.
Also $F_0$ increases strictly for $t\ge0$, since $x_0,N,A>0$.

\newpage
\subsection{Irreducibility and local admissibility}
\begin{lemma}[binomial test]\label{bin}
Let $L$ be a product of distinct primes. Suppose $\beta\in\Q^\times$
and for each prime $\ell\mid L$ there is a prime $r$ with
$\ell\nmid v_r(\beta)$. Then $Y^L-\beta$ is irreducible over $\Q$.
\end{lemma}
\begin{proof}
Use $v_r(a/c)=v_r(a)-v_r(c)$ on nonzero rational numbers.
For a monic rational factor of positive degree $h$, the product $z$ of
its roots, counted with multiplicity, is rational and nonzero by the
constant coefficient. Hence $z^L=\beta^h$ and
$L v_r(z)=h v_r(\beta)$. For each $\ell\mid L$ the specified valuation
forces $\ell\mid h$. Squarefreeness gives $L\mid h$, so $h=L$.
\end{proof}

\begin{prop}\label{nonlin}
The fixed family $\mathcal F=\{F_0,F_1,\ldots,F_K\}$ is admissible.
\end{prop}
\begin{proof}
Up to nonzero rational scalars and the invertible affine substitution
$Y=X$, the binomial parameters from \eqref{forms}--\eqref{ident} are
\[
           \beta_0=1/A,\qquad \beta_i=-d_i/(\ell_i A)\quad (i\ge1).
\]
For $\beta_0$ use the valuation $-e_j\equiv1\bmod\ell_j$ at every
$\ell_j$. For $\beta_i$ the same valuation works when $j\ne i$, since
$\ell_j>b_i$. At $j=i$ the denominator exponent is divisible by
$\ell_i$, so switch to any prime $r\mid b_i$. Then
$v_r(\beta_i)=m_i v_r(b_i)$ is prime to $\ell_i$ because both factors
are positive and smaller than $\ell_i$. Indeed
$v_r(b_i)\le\log_2 b_i<b_i<\ell_i$, even if $b_i$ is a high power.
Lemma~\ref{bin} proves rational
irreducibility, including for perfect-power bases.

It remains to check \eqref{adm} for the product. At 2 all values are
odd. At $r\in R$, \eqref{ident} gives $\pi_r$ and
$1+2c_{b_i,r}\pi_r$ modulo $r$, all nonzero by Lemmas Z and~\ref{lift}.

For an odd prime $r\mid n$, reduce the coefficients \emph{after} dividing
by $2n$. For $j\ge2$ the factor $N^j/(2n)=64\rho N^{j-1}$ vanishes
modulo $r$. Thus
\[
 F_0(t)\equiv F_0(0)+64\rho ALx_0^{L-1}t\pmod r .
\]
The slope is a unit since $(n,\rho)=1$, no $\ell_i$ divides $n$, and
$x_0$ is a unit. As $F_0$ ranges over $\F_r$, avoid $0$ and the
$K$ values $-(2\ell_i)^{-1}$. This is possible because $r>K+1$.

For every remaining prime, $N$ is invertible. Take $t$ with $X=0\bmod r$.
Now $2nF_0\equiv-1$ and $nF_i\equiv d_i\ne0$ since $r$ divides no base.
This case includes primes dividing $AL$. The product test proves
primitivity of every form. Gauss's lemma and the leading coefficients in
\eqref{forms} finish the proof.
\end{proof}

\newpage
\section{Exact-order return}
The next step is a statement about values, without any assertion that
such values occur. This separation lets us check the second appeal to H
only after the return from polynomial values to multiplicative orders
has been proved.

\begin{lemma}[quadratic characters]\label{qr}
For the fixed tuple in \eqref{forms}, fix an integer $t\ge1$ with $p=F_0(t)$ positive. Whenever $q_i=F_i(t)$ is prime, $q_i>b_i$ and
$\leg{b_i}{q_i}=1$.
\end{lemma}
\begin{proof}
We have $q_i=2\ell_i p+1>b_i$. Since $\ell_i\equiv1\pmod8$ and
$p\equiv3\pmod4$, we have $q_i\equiv7\pmod8$. Thus $(2/q_i)=1$.
This uses the actual multiplier in the residue of $q_i$. For odd
bases the formal symbol at 2 in Lemma Z had a different argument,
but its exponent was zero.

For an odd prime $r\mid b_i$, the shift vanishes modulo $r$.
Consequently $\ell_i\equiv n\equiv\nu_r$ and
$q_i\equiv1+2\nu_r\pi_r\pmod r$. The dividing-base column of the
table has symbol $\chi(r)$. Since $q_i\equiv3\pmod4$, reciprocity
gives
\[
              \leg r{q_i}=\chi(r)\leg{q_i}r=\chi(r)^2=1.
\]
Multiplying with the indicated multiplicities gives the result.
\end{proof}

\begin{prop}[exact order]\label{return}
For every integer $t\ge1$ for which $p=F_0(t)$ and $q_i=F_i(t)$
are both prime, we have $\ord_{q_i}(b_i)=p$.
\end{prop}
\begin{proof}
Write $g=\ord_{q_i}(b_i)$. Euler's criterion and
Lemma~\ref{qr} give $g\mid(q_i-1)/2=\ell_i p$.
For the second bound, reduce \eqref{ident} modulo $q_i$ and use
\eqref{root}. Since $\ell_i$ is odd,
\[
 b_i^{m_i}=d_i\equiv-\ell_i A X^L
          =\bigl(-w_i X^{L/\ell_i}\bigr)^{\ell_i}\pmod {q_i}.
\]
The quantity in parentheses is nonzero in the field, as $q_i\nmid b_i$.
Raising to $2p$ and applying Fermat gives $b_i^{2m_i p}\equiv1$.
It follows that
\[
 g\mid\gcd(\ell_i p,2m_i p)=p\gcd(\ell_i,2m_i)=p,
\]
since $\ell_i$ is an odd prime exceeding $m_i$. Finally
$1<b_i<q_i$ rules out $g=1$. Primality of $p$ now gives $g=p$.
\end{proof}
In particular the calculation needs no independence assumption between
the bases, and no exception for a denominator in a specialized
algebraic number. It takes place entirely in the prime field.

\newpage
\section{Main theorem and corollaries}
\begin{proof}[Proof of Theorem A]
For the given $B$ take Lemma Z's data, then lift to the requested vector
and choose distinct powers by Lemmas~\ref{lift} and~\ref{shift}.
Apply the linear restriction of H as in Proposition~\ref{linearprime}.
Fix one sufficiently large successful $u$. It determines $n$ and all
$\ell_i$, and hence $L,A,x_0$ and the family in \eqref{forms}.

By Proposition~\ref{nonlin} we can now apply $H(\mathcal F)$ to this
fixed family. At infinitely many positive integers $t$, the values
$p=F_0(t)$ and $q_i=F_i(t)$ are all prime. At each such $t$,
Proposition~\ref{return} gives the assigned order for every label.
For $i\ne j$, $q_i-q_j=2p(\ell_i-\ell_j)\ne0$. Counting the $k_b$
labels for $b$ proves \eqref{goal} simultaneously. Strict increase of
$F_0$ gives infinitely many distinct $p$.
\end{proof}

\begin{cor}[compatible pairs]\label{pair}
Assume H. Let $a,b\ge2$ be integers of the same parity with
$3\mid a$ if and only if $3\mid b$. For any integers $j,k\ge1$ there are infinitely
many primes $p$ with $E_a(p)\ge j$ and $E_b(p)\ge k$.
\end{cor}
\begin{proof}
Apply Theorem A to $\{a,b\}$, using $\max(j,k)$ if $a=b$.
\end{proof}

\begin{cor}[singleton and arbitrary fixed positive base]\label{single}
Assume H. For all integers $b\ge2$ and $k\ge1$ there are
infinitely many primes $p$ with $E_b(p)\ge k$.
In particular,
\[
                 \limsup_{\substack{p\to\infty\\p\ {\rm prime}}}E_b(p)=\infty .
\]
\end{cor}
\begin{proof}
Every singleton is compatible. For each fixed threshold the infinite
set of primes supplied by Theorem A is unbounded.
\end{proof}

\begin{cor}[base two]\label{two}
Assume H. For each integer $k\ge1$, infinitely many odd primes $p$ satisfy
$\omega(2^p-1)=E_2(p)\ge k$. In particular
$\limsup_{d\to\infty}E_2(d)=\sup_{d\ge1}E_2(d)=\infty$.
\end{cor}
\begin{proof}
Use Corollary~\ref{single} at $b=2$, omit $p=2$, and apply
Lemma~\ref{floor} with $b-1=1$. Prime indices alone give the limsup
over all positive integers.
\end{proof}

\subhead{Attribution}
The proof combines the Design J construction with Lemma Z in the
Mission J3 project. The compatible-pair theorem, the fixed-base theorem F
and the original base-two result P10 were obtained separately there.
The corollaries recover their counting conclusions. Their proofs here
are independent of the earlier proofs and make no separate priority
claim for these special cases.

\newpage
\section{Scope and limitations}
\subhead{Dependence of the two applications}
The first family has $K$ members and the second $K+1$. There is no
particular second family until a successful $u$ is chosen. Even its
degree $L$ depends on $u$. For a tuple satisfying the local data and bounds
used in \S5.1, the argument from \eqref{root} onward
requires only the corresponding nonlinear instance of H. The general
proof uses universal H in sequence. When $K=1$, Dirichlet's theorem
already supplies the linear prime values.

\subhead{Compatibility}
A common parity makes every difference $n-b_i^{m_i}$ odd for the same
choice of $n$. At 3 we need both $n$ and those differences to avoid
zero, as well as the character requirements when 3 divides a base.
The table treats the two uniform cases. These are sufficient conditions
for this construction. They do not establish an obstruction to other
methods. Indeed Lemma~\ref{floor} treats the all-ones vector for
every finite set of positive bases at least two, without H.

\subhead{What is counted}
The proof assigns distinct primes to all labels. It does not require
that one prime witness every base, or that the complete fibres for
different bases be disjoint. For instance, for $b=c^h$, $c\ge2$,
$h\ge1$ and $p\nmid h$, every order-$p$ witness for $c$ works for $b$
because powering changes an order $g$ to $g/\gcd(g,h)$. This follows
from $g\mid hj$ being equivalent to $g/\gcd(g,h)\mid j$.
Common-root examples can therefore inherit counts from a single base.

\subhead{Quantifiers}
Each fibre is finite, so one fixed $p$ cannot serve all targets.
The proof gives no onset bound, density, rate, or assertion about all
sufficiently large primes. It addresses positive bases and prime indices
only. The general unboundedness assertion remains conditional.

\section*{Appendix. A collision in the linear construction}
Take $B=\{5,625\}$ and three labels for each base. Here $R=\{5\}$,
$S_0=\varnothing$, $Q_0=\mu=4$, $K=6$, $S=\{7\}$ and $Q=D=12$.
As $5^4\equiv625^4\equiv2\pmod7$, we may take $\nu_7=3$.
The conditions modulo $8,3,5,7$ are respectively $2,2,3,3$.
They give $n_0=458$ and $M=840$. At 5 the parameter $\pi_5=3$
makes the dividing-base entry $4$ for both bases, even though 625 is
a square and has no sign to impose.

Choose $4,16,28$ for base 5. Starting the second list at 4 would
repeat $5^{16}=625^4$. Instead take $16,28,40$ for 625, giving
exponents $64,112,160$ when rewritten to base 5. The six powers are
distinct. The six differences from $458+840u$ reduce to $1,1,3,1$
at $8,3,5,7$, respectively. All remaining primes exceed seven. This checks
the linear admissibility directly, without asserting a prime hit.

\newpage
\begingroup
\renewcommand{\baselinestretch}{1.07}\small
\raggedright
\bibliographystyle{unsrt}
\bibliography{MISSION_J3_P10_ARCHITECTURE_C_REFERENCES_V1}
\endgroup
\end{document}